\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{153E56}
\definecolor{accent}{HTML}{006568}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent]{hyperref}
\hypersetup{pdftitle={Convolution Roots and Excess Sign Changes of the Quicksort Density},
  pdfauthor={Christopher D. Long},pdfkeywords={Quicksort, convolution roots, bell shape, cumulants, sign changes}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\bfseries\color{ink}Convolution Roots and Excess Sign Changes\\of the Quicksort Density}
\author{Christopher D. Long}
\date{December 8, 2026}

\begin{document}
\maketitle
\begin{abstract}
The limiting law of the centered Quicksort comparison count divided
by the input size has no convolution root of any integer order greater
than one. If $s_n$ counts sign changes of the $n$th derivative of its
density, then $s_{11}\ge13$ and $s_n-n\to\infty$. We give explicit
integer witnesses and rational error bounds for the two finite tests.
Divergence follows separately from a classification. Among positive
real analytic Schwartz densities with all exponential moments,
precisely the polynomial multiples of Gaussian densities have bounded
excess. The eventual excess then equals the degree of the polynomial.
\end{abstract}

\section{Questions about the limiting law}

In Hoare's Quicksort~\cite{Hoare} on $N$ distinct keys, compare a fresh uniform pivot
with each other key at every partition. For the comparison count $C_N$ and
$H_N=\sum_{j=1}^N 1/j$, put
\[
 Z_N=\frac{C_N-2(N+1)H_N+4N}{N}.
\]
The centering is exact \cite[before (1.1)]{FJ}. Counting ancestors gives
the internal path length interpretation of $C_N$. The limit law of $Z_N$
is that of $Z$ from
R\'egnier~\cite[Theorem~1]{Regnier} and
R\"osler~\cite[Theorems~2.1 and 3.1]{Rosler}. Its fixed point equation is
\begin{equation}\label{eq:fixed}
 Z\ \stackrel{\mathrm{law}}{=}\ UZ_1+(1-U)Z_2+g(U),\qquad
 g(u)=1+2u\log u+2(1-u)\log(1-u),
\end{equation}
where $Z_1,Z_2$ are copies of $Z$ and they and $U$, uniform on $(0,1)$,
are independent. All logarithms are natural. R\"osler's
Theorem~4.2 gives $\psi(t)=\E e^{tZ}<\infty$ for all real $t$.
Consequently $\psi$ extends to an entire function. The density $f$ is
strictly positive and belongs to the Schwartz class
\cite[Theorem~3.1 and Corollary~4.2]{FJ}. It is real analytic by
Zacharovas~\cite[Corollary~2]{Zacharovas}.

Fill~\cite[slide~46]{Fill} asked whether this law is infinitely divisible
and how often its density derivatives change sign. By a convolution
root of order $m$ we mean a probability measure $\rho$ on $\R$ for which
$\rho^{*m}$ is the law of $Z$. For a real function $h$ let $s(h)$ be
the supremum of the integers $r$ for which there are $r+1$ increasing
points with alternating nonzero values of $h$. We allow infinity.
Set $s_n=s(f^{(n)})$.

\begin{theorem}\label{thm:main}
The limiting Quicksort law has no convolution root of any integer order
$m\ge2$. Its density satisfies
\[
 s_{11}\ge13,\qquad \lim_{n\to\infty}(s_n-n)=+\infty.
\]
\end{theorem}

Hennequin's table of limiting cumulants \cite[p.~332]{Hennequin}
already indicates why infinite divisibility fails. The negative value
$\kappa_{12}<0$ is certified below in Section~\ref{sec:certificates}. If roots existed for arbitrarily large orders
$m$, a root would have log moment generating function $m^{-1}\log\psi$
near zero. Its twelfth moment would be
$\kappa_{12}/m+O(m^{-2})$, eventually negative. This leaves open the
existence of a square root or any other particular small order.
The first assertion of Theorem~\ref{thm:main} rules out every order.
It allows the possibility of a decomposition into nonidentical factors.

Every derivative contributes at least one more sign change than its
predecessor. Indeed, take any finite sequence of alternating nonzero
values and add one point at each end where the absolute value is
smaller than that of the adjacent sample. Decay at infinity allows
these choices. The mean value theorem on each consecutive interval
gives alternating nonzero values of the derivative. Thus $s_n\ge n$
and $s_n-n$ is nondecreasing. A density with $s_n=n$ for every $n$
is called strictly bell-shaped. Kwa\'snicki and Simon
\cite[Corollary~1.4]{KS} show that such a law is infinitely divisible.
Hence the earlier cumulant information alone implies an excess at
some order. Our results give a specific order and show that the
excess cannot stabilize.

For a different analytic function, the Riemann--Jacobi kernel,
Koide~\cite[Theorems~1.3 and 4.1]{Koide} gives a quantitative lower
bound on the excess and a general identity relating the zeros at two
successive orders. Here we classify positive densities with bounded
excess under the assumptions of Section~\ref{sec:poly}.

The divergence proof uses only published facts about the law. It does
not require the certificates or precise tail equivalents. We give the
analytic argument first, then derive a finite test at a prescribed
order and the arithmetic for both certificates. The conclusions are compatible with
unimodality and log-concavity of $f$.

\section{The polynomial of sign changes}\label{sec:poly}

In this section and the next two, $f$ may be any strictly positive
real analytic probability density in the Schwartz class with all real
exponential moments. We use $Z,\psi,s_n$ for the corresponding variable,
transform and counts. We adapt the construction of Kwa\'snicki and
Simon \cite[arXiv version, proof of Theorem~1.3, (2.8)--(2.9)]{KS}, who trace the
sign polynomial to Hirschman~\cite{Hirschman}. With extra sign changes,
polynomial terms survive the integrations by parts. Controlling those
terms is the main point of the argument.

Suppose $n\ge1$ and $s_n=n+d<\infty$. On the far right
$(-1)^n f^{(n)}\ge0$, and on the far left $f^{(n)}\ge0$. Indeed each
tail has a weak sign, fixed by integrating $n$ times from its infinite
endpoint and using $f>0$. Real analyticity excludes intervals of zeros.
It follows that $d$ is even. Write the sign-changing zeros in increasing
order as $n\alpha_1,\ldots,n\alpha_{n+d}$. Zeros without sign changes
are omitted. Define
\[
 P_n(z)=\prod_{j=1}^{n+d}(1-\alpha_jz),\qquad
 R_n(y)=\prod_{j=1}^{n+d}(y-\alpha_j),
\]
\[
 \mathrm d\mu_n(y)=\frac{(-1)^n n^{n+1}}{n!} f^{(n)}(ny)\dd y,\qquad
 \mathrm d\nu_n(y)=R_n(y)\dd\mu_n(y).
\]
Then $\nu_n$ is a nonzero positive measure with all moments. By
integration by parts the moments of $\mu_n$ below order $n$ vanish and
\begin{equation}\label{eq:a}
 \int y^{n+j}\dd\mu_n(y)=a_{n,j}
 :=\binom{n+j}{j}n^{-j}\E Z^j,\qquad j\ge0 .
\end{equation}
Write $A_n(z)=\sum_{j\ge0}a_{n,j}z^j$ as a formal power series.
On the imaginary axis use the function
\[
 A_n(it)=\E(1-itZ/n)^{-n-1}.
\]
Its Taylor coefficients at zero agree to every finite order with the
formal ones, by differentiation under the expectation. We make no
assertion of convergence of the series away from zero.

\begin{lemma}\label{lem:poly}
Put $c_{n,j}=[z^j]P_n(z)A_n(z)$. For $z=it$ we have
\begin{equation}\label{eq:cauchy}
 P_n(z) A_n(z)
 =\sum_{j=0}^{d-1}c_{n,j}z^j
     + z^d\int\frac{\mathrm d\nu_n(y)}{1-zy},
 \qquad
 c_{n,d+j}=\int y^j\dd\nu_n(y)\quad(j\ge0).
\end{equation}
The sum is empty when $d=0$.
\end{lemma}

\begin{proof}
For imaginary $z$, integration by parts $n$ times gives
$\int(1-zy)^{-1}\dd\mu_n(y)=z^n A_n(z)$.
Write $P_n(z)=\sum_{j=0}^{n+d}p_jz^j$, so
$R_n(y)=\sum_j p_j y^{n+d-j}$. For $z\ne0$ apply
\[
 \frac{y^k}{1-zy}=z^{-k}\left(\frac{1}{1-zy}
                         -\sum_{a=0}^{k-1}(zy)^a\right)
\]
to each term of $R_n$. Multiply by $z^d$ and integrate against $\mu_n$.
The first part gives $P_n A_n$. In the subtracted terms only
$a\ge n$ survives, with exponent $j+a-n$ between $0$ and $d-1$.
Matching Taylor coefficients at zero proves both identities, including
the value at zero. All integrations are justified by Schwartz decay.
\end{proof}

\section{What bounded excess would imply}\label{sec:bounded}

\begin{theorem}\label{thm:bounded}
Under the hypotheses of Section~\ref{sec:poly}, the excess $s_n-n$ is
bounded if and only if $f$ is the product of a polynomial and a Gaussian
density of positive variance. In that case the eventual excess equals
the degree of the polynomial.
\end{theorem}

\begin{proof}
Bounded excess is eventually a fixed even integer $d$ by monotonicity.
In what follows $n$ runs through these sufficiently large orders.
For every fixed $j$, $a_{n,j}\to\E Z^j/j!$. Also $A_n(it)\to\psi(it)$
uniformly on bounded real intervals. This follows by truncating $Z$,
using uniform convergence on the truncated set and the bound one on the
modulus of the integrand.

\paragraph{Bounding the roots.}
Suppress the dependence on $n$ in
\[
 r=\#\{j:|\alpha_j|>1\},\quad B=\prod_{|\alpha_j|>1}|\alpha_j|,
 \quad S=\sum_{|\alpha_j|\le1}\alpha_j,\quad
 V=\sum_{|\alpha_j|\le1}\alpha_j^2.
\]
For $|z|=\rho=(1+r+|S|+V)^{-1}$ we have $|P_n(z)|\le C B$.
Indeed the large factors divided by $|\alpha_j|$ contribute at most
$(1+\rho)^r$. For the others use
$|1-w|\le\exp(-\Re w+|w|^2/2)$.
Cauchy's estimate for the coefficients of $P_n$, followed by
multiplication by the first $d+1$ coefficients of the formal series
$A_n$, gives
\[
 |c_{n,j}|\le C_d B(1+r+|S|+V)^d,\qquad 0\le j\le d.
\]
Choose $T>1$ with $\psi(iT)\ne0$, possible by analyticity. In
\eqref{eq:cauchy} the integral at $iT$ is bounded in modulus by
$c_{n,d}$, the total mass of $\nu_n$. Since $|A_n(iT)|$ is bounded
away from zero, this bounds $|P_n(iT)|$ by a constant times the last
display. On the other hand,
\[
 |P_n(iT)|\ge B T^r(1+T^2)^{V/2}
\]
by concavity of $\log(1+T^2u)$ on $[0,1]$. Taking logarithms yields
\begin{equation}\label{eq:rootbound}
 r+V\le C_{T,d}\{1+\log(1+r+|S|+V)\}.
\end{equation}

\paragraph{Bounding the signed sum.}
Choose $0<t_0<1$ such that $|A_n(it)-1|\le1/2$ on $[0,t_0]$
for all large $n$. Put $\ell=d/2$. As a function of $u=t^2$, the real
part in \eqref{eq:cauchy} is a polynomial of degree below $\ell$ plus
\[
 (-1)^\ell\int\frac{u^\ell}{1+uy^2}\dd\nu_n(y).
\]
Its $\ell$th derivative has strict sign $(-1)^\ell$, since the
derivative of the integrand without the sign is
$\ell!/(1+uy^2)^{\ell+1}$. The moments of $\nu_n$ justify this
differentiation, also at zero from the right. For $\ell=0$ the real
part is positive. Thus the real part has at most $\ell$ zeros by
Rolle's theorem.

The product $P_n(it)A_n(it)$ is nonzero on this interval. A continuous
argument starting at zero stays within $(\ell+1)\pi$ of zero, since
a larger excursion crosses more than $\ell$ distinct odd multiples
of $\pi/2$. The argument of $A_n(it)$ is bounded by the disk condition.
The continuous argument of $P_n(it)$ at $t_0$ equals
$-\sum_j\arctan(t_0\alpha_j)$. Each large root contributes at most
$\pi/2$ in absolute value. For a small root, replacing the arctangent
by $t_0\alpha_j$ costs at most $C\alpha_j^2$. Hence
$|S|\le C_{d,t_0}(1+r+V)$. Substitution in \eqref{eq:rootbound}
bounds $r,V,|S|$ uniformly.

\paragraph{The limiting product.}
The entire functions $P_n/B$ are now locally uniformly bounded, since
\[
 |P_n(z)|/B\le (1+|z|)^r\exp(|S||z|+V|z|^2/2).
\]
By Montel's theorem a subsequence converges locally uniformly to an
entire function $P$. It is nonzero as a function because
$|P_n(i)|/B\ge1$. The Taylor coefficients of $P\psi$ in degrees
$d+j$ are
\[
 M_j=\lim_n c_{n,d+j}/B=\lim_n\int y^j\dd\nu_n(y)/B .
\]
Here and below limits are along the chosen subsequence. The first
equality follows coefficient by coefficient from \eqref{eq:a}.
In particular $M_j^2\le M_0M_{2j}$.

All $M_j$ with $j>0$ vanish. This is immediate if $M_0=0$.
Otherwise, if $M_{2j}>0$ for some $j>0$, Jensen's inequality for
the measures normalized to mass one gives
$M_{2jk}\ge M_0(M_{2j}/M_0)^k$ for all positive integers $k$.
This contradicts the infinite radius of convergence of $P\psi$.
The odd moments then vanish by the preceding square inequality.
Consequently $P\psi$ is a nonzero polynomial of degree at most $d$.

\paragraph{Recovering the density.}
The zeros of $P$, with multiplicity, form a finite submultiset of
those of $P\psi$. Factor out the real monic polynomial $D$ of these
zeros, using conjugation symmetry. The zero-free entire function
$P/D$ has the form $c e^g$, where $c$ is real and nonzero and
$g(0)=0$. The logarithm exists by simple connectivity, and $g$ is real
on the real line by continuity. The preceding growth estimate gives
$\Re g(z)\le C(1+|z|^2)$, first outside a large disk and then everywhere.
On a circle of radius $R$ the mean of $\Re g$ is zero. Its mean
absolute value is therefore at most twice the bound for its positive
part. Extracting its Fourier coefficients gives
$|[z^j]g|\le C'(1+R^2)/R^j$ for $j\ge1$. Sending $R$ to infinity
eliminates all degrees above two. We have proved
\begin{equation}\label{eq:normal}
 \psi(z)=Q(z)e^{az^2+bz},\qquad
 Q=(P\psi)/(cD),\qquad \deg Q\le d ,
\end{equation}
with $Q$ real, $Q(0)=1$ and $a,b$ real. The Riemann--Lebesgue lemma
gives $\psi(it)\to0$ as $|t|\to\infty$, forcing $a>0$.
If $\varphi$ is the normal density with mean $b$ and variance $2a$,
Fourier inversion gives $f=Q(-\mathrm d/\mathrm dx)\varphi$.
This is a polynomial of degree $\deg Q$ times $\varphi$, since
$\varphi^{(j)}/\varphi$ has degree exactly $j$.

Conversely, for a polynomial of degree $m$ times a Gaussian density,
the $n$th derivative is a polynomial of degree $n+m$ times the same
Gaussian. Its excess is at most $m$. In the bounded case just proved
we thus have $d\le m=\deg Q\le d$. This also proves the assertion
about eventual equality.
\end{proof}

\begin{corollary}\label{cor:tail}
The Quicksort density satisfies $s_n-n\to\infty$.
\end{corollary}
\begin{proof}
With $\gamma=(2-1/\log 2)^{-1}$, Janson
\cite[Theorem~1.1(i)]{Janson} gives
$\Pr(Z<-x)\le C\exp(-c e^{\gamma x})$ for large $x$ and some
$c,C>0$. A positive polynomial times a Gaussian density has mass at
least $\exp(-C' x^2)$ on $[-x-1,-x]$ for all large $x$, since the
polynomial is bounded below there by a positive constant. Theorem
\ref{thm:bounded} and monotonicity of the excess finish the proof.
\end{proof}

\section{A finite obstruction to the minimum count}

We return to \eqref{eq:cauchy} at a single order. For $s_n=n$ the
measure $\nu_n$ has total mass one, and formally $P_nA_n=H$, where
$H(z)=\sum_{j\ge0}z^j\int y^j\dd\nu_n(y)$.

\begin{proposition}\label{prop:log}
If $s_n=n$, then every real polynomial $p(x)=\sum_{i=0}^r p_i x^i$
satisfies
\begin{equation}\label{eq:sign-test}
 \sum_{i,j=0}^r p_i p_j[z^{i+j+2}]\log A_n(z)\ge0 .
\end{equation}
\end{proposition}

\begin{proof}
The contribution of $-\log P_n$ to the left side is
$\sum_j\int_0^1 u\alpha_j^2 p(u\alpha_j)^2\dd u\ge0$. We prove the
same positivity for $\log H$.

First suppose the probability measure is finitely supported. Let $D$
be diagonal with its support points on the diagonal and $v$ the unit
column vector of square roots of the masses. Then
$H=v^{\mathsf T}(I-zD)^{-1}v$. Use the formal identity
\[
 \log H=\int_0^1\frac{H-1}{1+u(H-1)}\dd u .
\]
Writing $B=I-u vv^{\mathsf T}$, the integrand is
$zv^{\mathsf T}D(I-zBD)^{-1}v$. Indeed, multiplication by $I-zBD$
shows that $(I-zBD)^{-1}v=(I-zD)^{-1}v/(1+u(H-1))$.
Since $B$ is positive semidefinite, set
$T=B^{1/2}DB^{1/2}$ and $w=B^{1/2}Dv$.
In degree $l\ge2$ the coefficient of the integrand is
$w^{\mathsf T}T^{l-2}w$. Its quadratic form in \eqref{eq:sign-test}
is $\|p(T)w\|^2$. Integration preserves the inequality.

For a general probability measure with all moments, truncate a variable
with this law to $[-M,M]$ and round to a grid of mesh $1/M$.
Each fixed moment converges by dominated convergence, and each formal
logarithm coefficient is a polynomial in finitely many moments. The
inequality therefore passes to the limit.
\end{proof}

The next section provides an explicit polynomial violating
\eqref{eq:sign-test} at $n=11$. Since a finite excess is even, that
will give $s_{11}\ge13$, including the possibility of infinitely many
changes.
\section{Finite moment certificates}\label{sec:certificates}

Two positivity tests will use the same cumulants of $Z$.  The integer
witnesses came from numerical searches for negative directions of
the corresponding quadratic forms. We give recurrences and rounding
rules to check them using rational arithmetic alone.
Hennequin \cite[p.~332]{Hennequin} already tabulated a negative
twelfth cumulant.  Hoffman and Kuba~\cite[arXiv version,
Theorem~6]{HK} record the rational-plus-zeta form below, crediting
Hennequin's thesis.  We derive a coefficient recursion suited to
the higher orders needed here.

\subsection{A diagonal recursion}

From here on $Z$ has the Quicksort law \eqref{eq:fixed}. Let $\gamma_E$ be Euler's constant.
Put
\[
 B(t)=e^{2\gamma_E t}\Gamma(1+2t)\psi(t)=\sum_{j\ge0}b_jt^j,
 \qquad L_h(t)=\prod_{i=1}^h(i+2t).
\]
Write $a_h=[t^h]L_h(t)B(t)$.  Thus $L_0=1$, $b_0=1$ and $b_1=0$ by centering.

\begin{lemma}\label{lem:cert-diag}
For every $n\ge0$,
\begin{equation}\label{eq:cert-diag}
 [t^n]e^{-t}L_{n+1}(t)B(t)=\sum_{h=0}^n a_h a_{n-h}.
\end{equation}
\end{lemma}

\begin{proof}
The Quicksort fixed point with toll
$1+2u\log u+2(1-u)\log(1-u)$ gives
\[
 e^{-t}B(t)=\int_0^1 B(ut)B((1-u)t)K(ut,(1-u)t;u)\,du,
\]
where
\[
 K(v,w;u)=
 \frac{\Gamma(1+2v+2w)}{\Gamma(1+2v)\Gamma(1+2w)}
 u^{2v}(1-u)^{2w}.
\]
Multiply by $L_{n+1}(t)$.  On the right substitute $t=v+w$ in
this multiplier before setting $v=ut$, $w=(1-u)t$.  The coefficient
of $v^hw^{n-h}$ acquires the weight $u^h(1-u)^{n-h}$.  We may
integrate this weight against the kernel before extracting the
coefficient, since on sufficiently small complex discs the integrand
is bounded by a constant times $[u(1-u)]^{-1/2}$.  The beta integral gives
\[
 \int_0^1 u^h(1-u)^{n-h}K(v,w;u)\,du
 =\frac{L_h(v)L_{n-h}(w)}{L_{n+1}(v+w)}.
\]
The denominator cancels the multiplier.  The coefficient therefore
factors as $a_h a_{n-h}$, proving \eqref{eq:cert-diag}.
\end{proof}

At order $n\ge2$ the coefficients of $b_n$ on the two sides of
\eqref{eq:cert-diag} are $(n+1)!$ and $2n!$.  Set $b_n=0$
temporarily, subtract the left side from the right, and divide by
$(n-1)n!$ to obtain $b_n$.  All operations here are exact over
$\mathbb Q$.  For any formal series $D(t)=1+\sum_{j\ge1}d_jt^j$
write $\lambda_j(D)=j[t^j]\log D(t)$.  From
$D(t)\sum_{j\ge1}\lambda_j(D)t^j=tD'(t)$ we obtain
\begin{equation}\label{eq:cert-log}
 \lambda_j(D)=j d_j-\sum_{i=1}^{j-1}\lambda_i(D)d_{j-i}.
\end{equation}
Let $c_j=(j-1)!\lambda_j(B)$.  For $|x|<1/2$ the beta integral gives
\[
 N^x\prod_{i=1}^N(1+x/i)^{-1}
 =\int_0^N y^x(1-y/N)^{N-1}\,dy\longrightarrow\Gamma(1+x)
\]
by domination by $(y^{-1/2}+y^{1/2})e^{-y/2}$ for $N\ge2$.
Expanding the logarithm near zero, the linear term tends to
$-\gamma_E x$ and the higher terms converge absolutely to
$\sum_{j\ge2}(-x)^j\zeta(j)/j$.  Hence
\begin{equation}\label{eq:cert-kappa}
 \kappa_1=0,\qquad
 \kappa_j=c_j-(-2)^j(j-1)!\zeta(j)\quad(j\ge2).
\end{equation}
For checks, $c_2=7$, $c_3=-19$ and
\[
 c_{12}=\frac{76372354431694636659849988531}{466996528845000000},
 \qquad -0.860<\kappa_{12}<-0.859.
\]
The last inequality follows already by summing $i^{-12}$ through
$i=100$ and bounding the remaining sum by $1/(11\cdot100^{11})$.

\subsection{Rational bounds and moment coefficients}

Use $M=1152$ and $S=2^{480}$ throughout.  For $2\le j\le90$ compute
\[
 T_j=\sum_{i=1}^M\left\lfloor
 \frac{(-1)^{i-1}}{i^j}\sum_{s=i}^{M}\binom Ms
 \right\rfloor,\qquad
 \zeta(j)\in
 \frac{[T_j,T_j+M+1]}{2^M(1-2^{1-j})}.
\]
Indeed, let $U$ be a product of $j$ independent uniform variables
on $(0,1)$.  Then $\mathbb E U^{i-1}=i^{-j}$, so the alternating
series gives $\mathbb E(1+U)^{-1}=(1-2^{1-j})\zeta(j)$.
Subtracting $(1-U)^M/(1+U)$ from $2^M/(1+U)$ leaves the polynomial
\[
 \sum_{i=1}^M(-U)^{i-1}\sum_{s=i}^M\binom Ms ,
\]
as multiplication by $1+U$ verifies.  The subtracted term lies in
$[0,1]$ and each signed floor loses less than one.  This proves the
stated bounds, including for negative summands.

For clarity, write $\mathcal R([l,u])=
 [\lfloor Sl\rfloor,\lceil Su\rceil]/S$.
Substitute the zeta intervals into \eqref{eq:cert-kappa} and apply
$\mathcal R$ to get intervals $K_j$ for the cumulants.
All subsequent expressions use ordinary interval sums and products,
taking the minimum and maximum of the four endpoint products.
Round only where $\mathcal R$ is indicated.  Exact numbers denote
singleton intervals.

Define $\mu_r(x)=r![t^r]\exp(x\log\psi(t))$.  Differentiation gives
\[
 \mu_0(x)=1,\qquad
 \mu_r(x)=x\sum_{j=2}^r\binom{r-1}{j-1}\kappa_j\mu_{r-j}(x)
 \quad(r\ge1).
\]
Thus $\deg\mu_r\le\lfloor r/2\rfloor$.  Enclose $[x^\ell]\mu_r(x)$
by $C_{r,\ell}$, with $C_{0,0}=1$, $C_{r,0}=0$ for $r>0$,
and zeros outside $0\le\ell\le\lfloor r/2\rfloor$.  In increasing
order of $r$ through 90 set
\begin{equation}\label{eq:cert-C}
 C_{r,\ell}=\mathcal R\left(
 \sum_{j=2}^r\binom{r-1}{j-1}K_j C_{r-j,\ell-1}\right),
 \qquad 1\le\ell\le\lfloor r/2\rfloor .
\end{equation}
Inclusion follows inductively.  In particular $\mathbb E Z^r=\mu_r(1)$
lies in $\sum_\ell C_{r,\ell}$.

\subsection{Obstruction to every integer convolution root}

\begin{proposition}\label{prop:cert-roots}
For no integer $m\ge2$ is the law of $Z$ the $m$-fold convolution
of one probability law on $\mathbb R$.
\end{proposition}

\begin{proof}
If $Y$ were such a summand, independence would give
$(\mathbb E e^{tY})^m=\psi(t)$, finite for all real $t$.
The positive real root near zero determines all the moments,
$\mathbb E Y^r=\mu_r(1/m)$.  In particular every real polynomial
$p(y)=\sum_{i=0}^d p_i y^i$ would satisfy
\[
 Q_p(m)=\sum_{i,j=0}^d p_i p_j\mu_{i+j}(1/m)
       =\mathbb E[p(Y)^2]\ge0.
\]
For example, $m\mathbb E Y^{12}=\kappa_{12}+O(1/m)$ excludes all
sufficiently large orders.  To exclude even small orders we use
the following five polynomials.  Column $b$ gives the coefficients
of $p^{[b]}$ in ascending degree, with blanks denoting zeros.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{r|rrrrr}
 i& b=2& b=3& b=5& b=7& b=8\\ \hline
0 & -318200005857 & -419346 & 5 & 2 & 0\\
1 & 2408681328537 & 1476209 & -788 & 55 & 1\\
2 & 13975887282611 & 20641372 & -1327 & -58 & -17\\
3 & -34950593400943 & -28402847 & 14150 & -880 & -25\\
4 & -70328418831598 & -117214656 & -1014 & 1461 & 180\\
5 & 161847987339725 & 202988921 & -54586 & 38 & -224\\
6 & 44575481020662 & 56155505 & 76994 & -1124 & 107\\
7 & -262571256726400 & -338874766 & -45232 & 671 & -20\\
8 & 152482717335209 & 320386233 & 13163 & -144 & 1\\
9 & 67175230152499 & -153694815 & -1855 & 10 & \\
10 & -131877053977635 & 43446384 & 100 &  & \\
11 & 81067833627141 & -7487911 &  &  & \\
12 & -28986730145463 & 769389 &  &  & \\
13 & 6788709736588 & -43032 &  &  & \\
14 & -1081918511423 & 1000 &  &  & \\
15 & 117825492459 &  &  &  & \\
16 & -8570490496 &  &  &  & \\
17 & 391901883 &  &  &  & \\
18 & -9718208 &  &  &  & \\
19 & 73104 &  &  &  & \\
20 & 1000 &  &  &  & \\
\end{array}
\]}

Here are explicit arithmetic instructions for the bounds below.
For each column of degree $d$ form the intervals
\[
 D_\ell=\sum_{i,j=0}^d p_i p_j C_{i+j,\ell},
 \qquad
 E_h(b)=\sum_{\ell=0}^{d-h}\binom{d-\ell}{h}b^{d-\ell-h}D_\ell.
\]
By the binomial theorem $E_h(b)$ encloses the coefficient of $z^h$
in $(b+z)^d Q_p(b+z)$.  For $b=2,3,5,7$, the ceilings of the
upper endpoints of $E_0(b)/b^d$ are respectively
\[
 -77662092546066375336684,\quad -540772619462,\quad
 -308167,\quad -424 .
\]
For $b=8$ we have $E_8(8)=[0,0]$ since $p_0=0$.  The ceilings of the
upper endpoints of $E_h(8)$ for $h=0,\ldots,7$ in order are
\[
 \begin{array}{rrrr}
 -18572309,&-111437587,&-60832420,&-13910109,\\
 -1630255,&-99359,&-2744,&-18 .
 \end{array}
\]
Consequently $m^8 Q_{p^{[8]}}(m)<0$ for every $m\ge8$ by taking
$z=m-8$.  Each of orders four and six would give a square root by
grouping the summands into two equal blocks.  This exhausts the
integers $m\ge2$.
\end{proof}

\subsection{The eleventh derivative}

For the series $A_{11}$ of \eqref{eq:sign-test}, enclose
$[z^r]A_{11}$ by $I_r$ and $[z^r]\log A_{11}$ by $J_r$.
Use $I_0=1$ and, for $1\le r\le90$, the following instances of
the moment formula and \eqref{eq:cert-log}:
\[
 \begin{aligned}
 I_r&=\mathcal R\left(\frac{\binom{11+r}{r}}{11^r}
                  \sum_\ell C_{r,\ell}\right),\\
 H_r&=\mathcal R\left(rI_r-\sum_{i=1}^{r-1}H_i I_{r-i}\right),
 \qquad J_r=\mathcal R(H_r/r).
 \end{aligned}
\]
Here $H_r$ encloses $\lambda_r(A_{11})$.  The integer coefficients
of the final witness $p$ are given by the two pairs of columns below.
{\small\setlength{\arraycolsep}{4pt}
\[
\begin{array}{r|r@{\qquad}r|r}
 i&p_i&i&p_i\\ \hline
0 & -534826 & 23 & 416785018538991610617514\\
1 & 16926860 & 24 & -589543920378433720586465\\
2 & 863099254 & 25 & 655219583170401982800722\\
3 & -5411513573 & 26 & -566877743669683128741645\\
4 & -211200689008 & 27 & 359948495672198939168553\\
5 & 1165552850876 & 28 & -128550322618603323016688\\
6 & 20168958535077 & 29 & -39663069403243493614103\\
7 & -146891069491679 & 30 & 112021287087974324942727\\
8 & -777104943258544 & 31 & -109980254056359779360478\\
9 & 9463500400626483 & 32 & 75508867762584336669348\\
10 & -2099776490546461 & 33 & -40553082322388144596810\\
11 & -288033093494276915 & 34 & 17685106493675581039507\\
12 & 1076176376337602362 & 35 & -6351318644489392133901\\
13 & 2374101930333398609 & 36 & 1884667509275415091316\\
14 & -28534054689598288197 & 37 & -460464086412521190385\\
15 & 68392932195242437903 & 38 & 91767942962342950736\\
16 & 130456697692622221274 & 39 & -14685194181955820181\\
17 & -1292023329076557789842 & 40 & 1841614265865148253\\
18 & 3573039332077464517820 & 41 & -174292968759566323\\
19 & -2181721894024502937211 & 42 & 11701091810172783\\
20 & -19243247075039520793094 & 43 & -496410866569442\\
21 & 88515366664831409203395 & 44 & 10000000000000\\
22 & -226696510320273534986324 &  & \\
\end{array}
\]}
Summing the intervals with these signed multipliers, and rounding
only the two final endpoints outwards to integers, gives
\[
 \sum_{i,j=0}^{44}p_i p_j J_{i+j+2}
 \ \subseteq\ [-67275493,-67275492].
\]
The largest index is $2\cdot44+2=90$.  This violates
\eqref{eq:sign-test} for $n=11$, excluding exactly eleven sign
changes.  The lower bound and parity for finite counts consequently
give $s_{11}\ge13$, also valid if the count is infinite.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:cert-roots} proves the convolution assertion.
The last certificate and Proposition~\ref{prop:log} give the lower
bound at order eleven. Corollary~\ref{cor:tail} gives divergence.
\end{proof}

\section*{Scope and further questions}
The square tests use identical summands. Whether there is a decomposition
into two independent nondegenerate summands of different laws remains
a separate question. The sign test gives no upper bound on $s_{11}$.
Determining the first $n$ with $s_n>n$, finding a quantitative growth
bound for the excess and deciding unimodality are natural next problems.

\paragraph{AI assistance.}
OpenAI Codex contributed proof arguments and manuscript text and assisted with the literature search,
computational verification and internal proof audits.

\end{document}